\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\PP}{\mathcal P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\lawto}{\xrightarrow{\mathrm d}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\conv}{conv}

\title{Facet fluctuations of random polytopes in a circular cylinder}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(F_n\) be the number of facets of the convex hull of \(n\) independent
uniform points in a three-dimensional circular cylinder. We prove that
\(\operatorname{Var} F_n\sim \sigma^2 n^{1/3}\) for a positive constant
\(\sigma^2\) and that \(n^{-1/6}(F_n-\mathbb E F_n)\) converges in law
to \(N(0,\sigma^2)\). We express the constant as an absolutely convergent
covariance series for a stationary process of supporting triples.
The limit geometry is parabolic in the angular coordinate and affine
in the axial coordinate. A cap can span a large angle while occupying
a thin layer near an end of the cylinder. We control the variance
contributed by such caps by grouping them according to both extents.
Resampling the smaller of two angular neighborhoods then gives
summable bounds on covariances between different scales.
\end{abstract}

\section{Introduction}

Let
\[
 K=\{(x,y,z)\in\R^3:x^2+y^2\le 1,\ |z|\le 1\},
 \qquad K_n=\conv\{X_1,\ldots,X_n\},
\]
where the \(X_i\) are independent with density \(1/(2\pi)\) on \(K\).
We write \(F_n=f_2(K_n)\) for the number of facets of \(K_n\).
An invertible affine map preserves the face numbers and carries uniform
measure to uniform measure on the image. Thus the choice of radius and
height entails no loss of generality.

The cylinder is the product of a disk and an interval. Dwyer
\cite{Dwyer} studied expected hull complexity in products of balls.
For a general class of block-beta distributions, Besau, Gusakova and
Th\"ale \cite[Theorem~1.1]{BGT} determined the order of the expected
facet number. Their result gives \(\E F_n\asymp n^{1/3}\) in the
present setting. The general lower bound of B\'ar\'any and Reitzner
\cite{BR} implies \(\Var F_n\ge c n^{1/3}\) for all large \(n\), as
we explain in Section~\ref{sec:positive}. In
\cite[Open Problem~5.6]{BGT}, Besau, Gusakova and Th\"ale ask for variance
asymptotics and a central limit theorem with a rate of convergence.
We obtain the variance asymptotics and the qualitative central limit
theorem for the uniform law on \(K\).

The lateral surface of \(K\) has one vanishing principal curvature,
and it meets the two bases along circular edges. In particular, the
smoothness and positive curvature hypotheses of the variance theorem
of Calka and Yukich \cite{CY} fail here. The two tangential directions
play different roles even far from the edges. A vertical cutting plane
at distance \(\delta\) from a parallel supporting plane cuts off a cap
of angular extent of order \(\sqrt{\delta}\) and volume of order
\(\delta^{3/2}\). To see a bounded expected number of points in such a
cap one takes \(\delta\) of order \(n^{-2/3}\), leaving the full axial
interval intact. Tilting the plane can reduce the axial extent and
allow a much larger angular span at the same volume.

\subsection{The limit process and the main result}

Let \(\PP\) be a Poisson process on
\(\R\times[0,\infty)\times[-1,1]\) with intensity
\(dt\,dh\,dz/(2\pi)\). For \(c,b\in\R\) and \(d>0\), define
\begin{equation}\label{eq:parabola}
 Q(c,b,d)=\{(t,h,z): h+(t-c)^2/2<d-|b|+bz\}.
\end{equation}
An unordered triple of points of \(\PP\) is a \emph{supporting triple}
if its points satisfy equality in \eqref{eq:parabola} for some
\((c,b,d)\) and \(\PP\cap Q(c,b,d)=\varnothing\).
Almost surely the parameters are unique for each such triple, as we
verify in Section~\ref{sec:geometry}. We call \(c\) the center and
\(\sqrt d\) the width parameter. Let \(Z(I)\) count the supporting
triples with center in \(I\), and put \(Z_j=Z([j,j+1))\) for \(j\in\Z\).
Translation of \(t\) translates the centers by the same amount, so
the process of centers is stationary.

\begin{theorem}\label{thm:main}
For every bounded interval \(I\), \(Z(I)\) is almost surely finite
and square integrable. The series
\begin{equation}\label{eq:sigma}
 \sigma^2=2\pi\sum_{k\in\Z}\Cov(Z_0,Z_k)
\end{equation}
converges absolutely and \(0<\sigma^2<\infty\). As \(n\to\infty\),
\[
 n^{-1/3}\Var F_n\longrightarrow\sigma^2,
 \qquad
 n^{-1/6}(F_n-\E F_n)\lawto N(0,\sigma^2).
\]
\end{theorem}

\begin{corollary}
The same limits hold for the numbers of vertices and edges of \(K_n\)
with variance constants \(\sigma^2/4\) and \(9\sigma^2/4\), respectively.
\end{corollary}
\begin{proof}
For \(n\ge4\) the hull is almost surely a simplicial three-polytope.
Counting edge-facet incidences and applying Euler's formula gives
\(f_1(K_n)=3F_n/2\) and \(f_0(K_n)=2+F_n/2\).
\end{proof}

\subsection{Outline of the proof}

We measure angles in units of \(n^{-1/3}\) and radial deficits in
units of \(n^{-2/3}\). The rescaled circumference is \(T=2\pi n^{1/3}\).
In these coordinates the mean number of points in a cap of angular
width comparable to \(s\) and axial extent comparable to \(l\) is of
order \(s^3l\). Thus for arbitrarily large \(s\) there are caps for
which the probability of being empty stays bounded away from zero.

Section~\ref{sec:wide} bounds the variance of the count from widths
exceeding \(R\) by \(CT/R\), both for a Poisson sample and for a
sample of fixed size. For the limiting process a further difficulty
arises when summing absolute covariances. A wide cap can interact with
many unit intervals. In Section~\ref{sec:series} we resample the region
determining the smaller scale and estimate the probability of a change
in the thin axial layer relevant to the larger scale.
Sections~\ref{sec:local} and~\ref{sec:transfer} establish the two limits
at fixed \(R\) and then remove the cutoff. Finally, in
Section~\ref{sec:positive} we prove positivity by exhibiting independent
local changes to the hull.

\section{Scaled caps and supporting planes}\label{sec:geometry}

Set \(a=n^{1/3}\) and \(T=2\pi a\). We use either the original sample
of size \(n\) or a Poisson process on \(K\) with mean count \(n\) and
uniform intensity. Off the axis, a null set, put
\[
 t=a\arg(x+iy)\pmod T,\qquad h=a^2(1-r),\qquad r=\sqrt{x^2+y^2}.
\]
In the coordinates \((t,h,z)\) both samples have mean measure
\begin{equation}\label{eq:measure}
 \nu_a(dt\,dh\,dz)=\frac{1-h/a^2}{2\pi}\,dt\,dh\,dz,
 \qquad 0\le h\le a^2,\quad |z|\le1.
\end{equation}
Indeed, the polar area element is \(r\,dr\,d\arg(x+iy)\) and \(a^3=n\).
We use \(a=\infty\) for the process \(\PP\) on the line, with intensity
\(\nu_\infty\) as in Section~1. Let \(\rho\) denote distance on the
circle of circumference \(T\) or on the line, as appropriate.

Define
\[
 D_a(u,h)=a^2-(a^2-h)\cos(u/a)\quad(a<\infty),
 \qquad D_\infty(u,h)=h+u^2/2.
\]
For a slope \(b\in\R\), put \(e=1\) if \(b\ge0\) and \(e=-1\) otherwise.
Use the open caps
\begin{equation}\label{eq:cap}
 Q_a(c,b,d)=\{(t,h,z): D_a(t-c,h)+|b|(1-ez)<d\},
 \qquad d>0.
\end{equation}
In particular \(Q_\infty=Q\). For finite \(a\) these caps are the
intersections of \(K\) with the half-spaces
\begin{equation}\label{eq:half}
 x\cos(c/a)+y\sin(c/a)+(b/a^2)z>1+(|b|-d)/a^2.
\end{equation}
Normalizing the horizontal component of the outer normal to length one
gives this form for every oriented nonhorizontal plane through an
interior point. Indeed, the maximum of the linear functional on the
left is \(1+|b|/a^2\), so \(d>0\).

For finite \(a\) let \(H_a\) count unordered triples once for each
orientation of their plane with empty open cap. We also refer to these
oriented triples as supporting triples. Almost surely no three
sample points are collinear, no triple plane is horizontal and no four
points are coplanar, by absolute continuity. With at least four points,
\(H_a\) is the facet number. With exactly three points it is two,
and with fewer than three it is zero.

On the line, the parameters of a triple are determined by
\begin{equation}\label{eq:linear}
 \begin{aligned}
 h_i+t_i^2/2&=A+Bt_i+Cz_i,\qquad i=1,2,3,\\
 c&=B,\qquad b=C,\qquad d=A+B^2/2+|C|.
 \end{aligned}
\end{equation}
Almost surely the rows \((1,t_i,z_i)\) form a nonsingular matrix,
and no fourth point satisfies the same equation. This follows from
the joint densities conditional on the point count in bounded boxes,
followed by a countable exhaustion. Equality in \eqref{eq:cap} gives
\(d\ge h_i>0\) almost surely. The triple counts are measurable since
one can enumerate triples in bounded boxes, test their caps for
emptiness and exhaust the space.

For both geometries define
\begin{equation}\label{eq:width}
 w=\min\{a,\sqrt d\},\qquad
 \ell=\min\{2,d/|b|\},
\end{equation}
with \(\ell=2\) for \(b=0\). We call \(w\) the width and \(\ell\) the
axial extent. The truncation of \(w\) at \(a\) allows for planes with
arbitrarily large \(d\).

\begin{lemma}\label{lem:box}
Every point satisfying the closed inequality in \eqref{eq:cap} obeys
\begin{equation}\label{eq:local}
 \rho(t,c)\le5w,\qquad h\le w^2,\qquad 0\le1-ez\le\ell.
\end{equation}
Moreover \(D_a(t-c,h)\le h+\rho(t,c)^2/2\).
\end{lemma}
\begin{proof}
For finite \(a\), write \(u=\rho(t,c)/a\). Then
\[
 D_a(t-c,h)=h+(a^2-h)(1-\cos u).
\]
This gives the upper bound and \(D_a\ge h\). If \(h<a^2/2\), use
\(1-\cos u\ge2u^2/\pi^2\) on \([0,\pi]\). If \(h\ge a^2/2\), use
\(\rho(t,c)\le\pi a\). In both cases \(D_a\ge\rho(t,c)^2/(2\pi^2)\),
which gives the angular estimate when \(w=\sqrt d\). When \(w=a\)
the angular and radial estimates follow from the coordinate domain.
For \(a=\infty\) they follow directly from \(D_\infty\).
The last bound in \eqref{eq:local} follows from
\(|b|(1-ez)\le d\) and \(|z|\le1\).
\end{proof}

\section{The variance contributed by wide caps}\label{sec:wide}

For \(a<\infty\) let \(H_a^R\) count the terms of \(H_a\) with
\(w\le R\), where \(w\) is given by \eqref{eq:width}.
The estimate below will allow us to take the limit in
\(n\) before sending \(R\) to infinity.

\begin{proposition}\label{prop:wide}
For both sampling laws, \(n\ge4\) and \(R\ge1\),
\begin{equation}\label{eq:wide}
 \Var(H_a-H_a^R)\le C T/R
\end{equation}
with an absolute constant \(C\).
\end{proposition}

\subsection{Local bounds at a given scale}

Take \(s=2^j\), \(j\in\Z\), and \(l\in\{2,1,1/2,\ldots\}\).
Fix a sign \(e\) and consider the class
\begin{equation}\label{eq:class}
 s/2<w\le s,\qquad l/2<\ell\le l,\qquad \mu=s^3l.
\end{equation}
We may impose any further deterministic measurable condition on the
generating triple and its orientation. For finite \(a\), only \(s<2a\)
occur. Partition the circle into \(\lceil16T/s\rceil\) equal half-open
cells, or the line into half-open cells of length \(s/16\).
Each cell \(J\) has length between \(s/32\) and \(s/16\).
Let \(Y_J\) count the supporting triples in the class with center in
\(J\), counting orientations in the finite case.

By Lemma~\ref{lem:box}, all generating points and all points that
could invalidate the emptiness test lie in
\[
 B_J=\{(t,h,z):\rho(t,J)\le5s,\ h\le s^2,\ 1-ez\le l\}.
\]
All regions are understood to be intersected with the coordinate
domain. At fixed \(s,l,e\), each \(B_J\) meets at most a constant
number of other boxes, by the bounds on cell lengths. The same argument
bounds the number of boxes containing any one point, including on the
circle when the angular interval wraps around.

Every cap of this class centered in \(J\) contains
\[
 U_J=\{(t,h,z): t\in J,\ h<s^2/64,\ 1-ez<l/8\}.
\]
Indeed \(D_a\le s^2/64+(s/16)^2/2\) there, \(d>s^2/4\), and
\(|b|l/8\le d/4\) since \(l<2\ell\). These estimates hold also when
\(w=a\) and \(d\) is arbitrarily large. On \(U_J\) the density in
\eqref{eq:measure} is bounded below uniformly since \(s<2a\).
Consequently, in either geometry,
\begin{equation}\label{eq:boxes}
 \nu_a(B_J)\le C\mu,\qquad \nu_a(U_J)\ge c_0\mu .
\end{equation}
Here and below positive constants in estimates may change from one
occurrence to the next. Subscripts indicate dependence on a parameter.

\begin{lemma}\label{lem:moment}
For either Poisson process and every integer \(q\ge1\),
\begin{equation}\label{eq:moment}
 \|Y_J\|_q\le C_q(\mu^{1/(2q)}+\mu^3)\exp(-c_q\mu).
\end{equation}
For centers in any interval of length at most \(Ls\), the same bound
holds with \(C_q\) replaced by \(C_{q,L}\).
\end{lemma}
\begin{proof}
Write \(N(B)\) for the point count in \(B\). Since \(U_J\) must be
empty whenever \(Y_J>0\),
\[
 Y_J\le2N(B_J)^3\ind_{\{N(U_J)=0\}}.
\]
A Poisson or binomial count of mean \(\lambda\) has \(m\)-th moment
at most \(C_m(\lambda+\lambda^m)\) for integers \(m\ge1\). This follows
by expanding in falling factorials, whose expectations in order \(i\)
are at most \(\lambda^i\). Cauchy--Schwarz and \eqref{eq:boxes} give
\[
 \E Y_J^q\le 2^q(\E N(B_J)^{6q})^{1/2}
             \exp(-\nu_a(U_J)/2).
\]
Taking \(q\)-th roots proves \eqref{eq:moment}. An interval of length
at most \(Ls\) meets at most \(32L+2\) cells, so the triangle inequality
gives the second assertion.
\end{proof}

\subsection{Variance estimates for a class}

\begin{proof}[Proof of Proposition~\ref{prop:wide}]
On the finite circle put \(Y=\sum_JY_J\) for a class as in
\eqref{eq:class}. In the Poisson case disjoint boxes give independent
counts. There are \(O(T/s)\) pairs of intersecting boxes, including
diagonal pairs. Bounding the corresponding covariances by
\(\|Y_J\|_2\|Y_{J'}\|_2\) and using Lemma~\ref{lem:moment} yields
\begin{equation}\label{eq:poisson-class}
 \Var Y\le C(T/s)(\mu^{1/2}+\mu^6)e^{-c_0\mu}.
\end{equation}

For the fixed sample, replace \(X_i\) by an independent copy \(X_i'\)
and mark the resulting variables with a superscript \((i)\). We use
\[
 \Var Y\le\sum_{i=1}^n\E (Y-Y^{(i)})^2 .
\]
Indeed the martingale differences for the successive revelations of
\(X_1,\ldots,X_n\) are \(\E[Y-Y^{(i)}\mid X_1,\ldots,X_i]\).
Orthogonality and conditional Jensen's inequality give the bound.

A cell can change only if \(X_i\) or \(X_i'\) lies in \(B_J\).
The bounded overlap thus gives
\((Y-Y^{(i)})^2\le C\sum_J(Y_J-Y_J^{(i)})^2\).
Write \(M\) for the counting measure of the other \(n-1\) points.
For each summand,
\[
 (Y_J-Y_J^{(i)})^2
 \le C\ind_{\{X_i\in B_J\ \text{or}\ X_i'\in B_J\}}
      (1+M(B_J))^6\ind_{\{M(U_J)=0\}} .
\]
The first indicator is independent of the remaining factors and has
expectation at most \(2\nu_a(B_J)/n\). Further,
\[
 \Prob\{M(U_J)=0\}\le\exp\bigl(-(n-1)\nu_a(U_J)/n\bigr).
\]
Cauchy--Schwarz, the twelfth moment bound used in
Lemma~\ref{lem:moment} and \eqref{eq:boxes} now give, upon summing
over \(i\) and \(J\),
\begin{equation}\label{eq:binomial-class}
 \Var Y\le C(T/s)\mu(1+\mu^6)e^{-c_0\mu}.
\end{equation}

For every \(\delta,c>0\),
\begin{equation}\label{eq:dyadic}
 \sup_{s>0}\sum_{l\in\{2,1,1/2,\ldots\}}
 (s^3l)^\delta e^{-cs^3l}<\infty.
\end{equation}
The terms with \(s^3l\le1\) are bounded by a geometric series.
Above one, each interval \((2^j,2^{j+1}]\) contains at most one
value of \(s^3l\). Hence the sum of the standard deviations in
\eqref{eq:poisson-class} or \eqref{eq:binomial-class} over \(l\)
and both signs is at most \(C\sqrt{T/s}\).
Impose the additional restriction \(w>R\) in each class and apply
the \(L^2\) triangle inequality to the centered counts. This gives
\[
 \sqrt{\Var(H_a-H_a^R)}
 \le C\sum_{\substack{s=2^j\\s>R}}\sqrt{T/s}
 \le C'\sqrt{T/R}.
\]
Passage to infinite sums is justified by domination of the uncentered
partial counts by twice the cube of the total sample size.
\end{proof}

\section{Absolute summability of the limiting covariances}\label{sec:series}

We now work on the line with \(\PP\). Group the widths into scales
\(s\in\mathcal S=\{1,2,4,\ldots\}\), using \(w\le1\) for \(s=1\)
and \(s/2<w\le s\) for \(s>1\). Let \(Z_j^s\) be the corresponding
part of \(Z_j\), with both signs and all axial extents included.
These counts are jointly stationary under shifts of the index \(j\).

\begin{lemma}\label{lem:unit}
For every integer \(q\ge1\),
\[
 \sup_{s\in\mathcal S}
 \left\|\sum_{j=0}^{s-1} Z_j^s\right\|_q<\infty,
 \qquad
 \|Z_0^s\|_2\le C s^{-1/2}.
\]
In particular \(Z_j=\sum_{s\in\mathcal S} Z_j^s\) almost surely and in
\(L^2\).
\end{lemma}
\begin{proof}
For \(s>1\), apply Lemma~\ref{lem:moment} on the interval \([0,s)\)
and sum over \(l,e\) by \eqref{eq:dyadic}. Monotone convergence of
the \(q\)-th powers justifies the infinite sum of nonnegative counts.
For \(s=1\) all relevant points lie in
\([-5,6]\times[0,1]\times[-1,1]\) by \eqref{eq:local}, so a Poisson
count cubed suffices. By nonnegativity and stationarity,
\[
 s\,\E[(Z_0^s)^2]\le\E\left(\sum_{j=0}^{s-1}Z_j^s\right)^2\le C.
\]
The resulting \(L^2\) norms are summable over the dyadic scales.
\end{proof}

Thus \(Z(I)\) is square integrable for every bounded \(I\), by covering
\(I\) with finitely many unit intervals. To sum the covariances it is
important to exploit the axial restriction at the larger of two scales.

\begin{lemma}\label{lem:resample}
For \(s,S\in\mathcal S\) with \(s\le S\),
\begin{equation}\label{eq:cross}
 \sum_{k\in\Z}|\Cov(Z_0^s,Z_k^S)|
 \le C s^{-1/2}(s/S)^{3/4}.
\end{equation}
\end{lemma}
\begin{proof}
For \(S=1\), \eqref{eq:local} gives independence outside a fixed
range and Lemma~\ref{lem:unit} suffices. Suppose \(S>1\). Fix \(l,e\)
at scale \(S\), write \(V_k\) for that part of \(Z_k^S\), and put
\(\mu=S^3l\). Replace the restriction of \(\PP\) to
\[
 B=[-5s,1+5s]\times[0,s^2]\times[-1,1]
\]
by an independent copy, leaving the exterior unchanged. Denote the
new counts by \(V_k'\). Since \(Z_0^s\) depends only on the original
restriction to \(B\), the entire family \((V_k')_k\) is independent
of \(Z_0^s\) and has the law of \((V_k)_k\).

By \eqref{eq:local}, \(V_k=V_k'\) for \(|k|>12S\). For any difference
to occur, the original or the replacement process must place at least
one point in \(B\cap\{1-ez\le l\}\). Denote this event by \(E\).
Since \(s\ge1\), the volume bound gives
\[
 \Prob(E)\le C s^3l=C\mu(s/S)^3.
\]
Using \(\Cov(Z_0^s,V_k)=\E[Z_0^s(V_k-V_k')]\) and then H\"older's
inequality with exponents \(2,4,4\), we obtain
\begin{align*}
 \sum_k|\Cov(Z_0^s,V_k)|
 &\le \E\left[Z_0^s\ind_E
             \sum_{|k|\le12S}(V_k+V_k')\right]\\
 &\le \|Z_0^s\|_2\,\Prob(E)^{1/4}
        \left\|\sum_{|k|\le12S}(V_k+V_k')\right\|_4\\
 &\le C s^{-1/2}\mu^{1/4}(s/S)^{3/4}
         (\mu^{1/8}+\mu^3)e^{-c_0\mu}.
\end{align*}
The last norm is bounded by applying Lemma~\ref{lem:moment} twice
on an interval of length at most \(25S\). Taking this norm after
summing over the possible centers avoids a factor of order \(S\).
Summing over \(l,e\) by \eqref{eq:dyadic} proves \eqref{eq:cross}.
\end{proof}

For \(s>S\), stationarity interchanges the roles of the two scales
upon replacing \(k\) by \(-k\). Summing the bound in
Lemma~\ref{lem:resample} first over
\(S\ge s\) and then over \(s\) gives
\begin{equation}\label{eq:total}
 \sum_{s,S\in\mathcal S}\ \sum_{k\in\Z}|\Cov(Z_0^s,Z_k^S)|<\infty.
\end{equation}
By Lemma~\ref{lem:unit} we can expand each covariance in
\eqref{eq:sigma} in \(L^2\), and \eqref{eq:total} proves absolute
convergence. Denote by \(Z_R(I)\) the count with \(w\le R\) and set
\(Z_{j,R}=Z_R([j,j+1))\). It follows that
\begin{equation}\label{eq:vr}
 v_R:=\sum_{k\in\Z}\Cov(Z_{0,R},Z_{k,R})
 \xrightarrow[R\in\mathcal S]{R\to\infty}
 v:=\sum_{k\in\Z}\Cov(Z_0,Z_k).
\end{equation}
Indeed, dyadic truncation retains exactly the pairs \(s,S\le R\)
in the expansion. For each finite \(R\) the sum defining \(v_R\)
has only finitely many nonzero terms by \eqref{eq:local}.

\section{Poisson limits at bounded width}\label{sec:local}

Fix \(R\ge1\) throughout this section and let \(a>R\) tend to infinity.
For the Poisson sample on the circle let \(Y_a(I)\) count the terms of
\(H_a^R\) with centers in \(I\), reading intervals modulo \(T\).

\begin{lemma}\label{lem:coupling}
For any finite family of bounded half-open intervals \(I_1,\ldots,I_m\)
on the line, the vector \((Y_a(I_j))_{j=1}^m\) converges in distribution
and in all joint moments to \((Z_R(I_j))_{j=1}^m\).
\end{lemma}
\begin{proof}
Choose \(M\) so that enlarging each interval by \(5R+1\) at both
ends leaves it inside \((-M,M)\). For \(T>2M\) identify this interval
with its image on the circle. Lemma~\ref{lem:box} shows that in either
model it suffices to consider points in
\[
 W=[-M,M]\times[0,R^2]\times[-1,1].
\]
Give the points of \(\PP\) in \(W\) independent uniform marks in
\([0,1]\). Retaining the points with marks at most \(1-h/a^2\)
gives the Poisson restriction with intensity \eqref{eq:measure} by
independent thinning. Almost surely all points of this finite set
are retained for all sufficiently large \(a\).

For each triple in \(W\) put \(r_i=1-h_i/a^2\) and solve
\begin{equation}\label{eq:finite-plane}
 a^2(1-r_i\cos(t_i/a))
   =A_a+B_a\,a r_i\sin(t_i/a)+C_a z_i,\qquad i=1,2,3.
\end{equation}
The left side tends to \(h_i+t_i^2/2\), and the coefficient rows
tend to \((1,t_i,z_i)\). By nonsingularity in \eqref{eq:linear}
the solutions exist eventually and converge to \((A,B,C)\).
To identify the cap, take the strict less-than side of
\eqref{eq:finite-plane}. With \(\alpha=\arctan(B_a/a)\), rearranging
and multiplying by \(\cos\alpha/a^2\) gives \eqref{eq:half} with
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 c_a&=a\alpha,\qquad b_a=C_a\cos\alpha,\\
 d_a&=a^2(1-\cos\alpha)+(A_a+|C_a|)\cos\alpha .
 \end{aligned}
\end{equation}
Since \(a\alpha\to B\) and \(a^2(1-\cos\alpha)\to B^2/2\), the
parameters in \eqref{eq:parameters} converge to those in
\eqref{eq:linear}. The opposite
orientation has center \(c_a+T/2\) modulo \(T\), outside every fixed
interval under consideration for all sufficiently large \(a\).

Almost surely no limiting center lies at an interval endpoint and no
limiting \(d\) equals \(R^2\). Indeed, conditional on the count in \(W\)
and the pairs \((t_i,z_i)\), the heights have a joint density, and the
map from a triple of heights to \((A,B,C)\) is invertible affine.
Both kinds of exceptional sets have Lebesgue measure zero in these
parameters. Since \(a>R\), the width test is simply \(d_a\le R^2\).
Thus all center and width tests eventually agree with their limits.
So do the strict tests on fourth points in \(W\), by the absence of
ties. For triples passing the first two tests no exterior point can
interfere. This proves eventual equality of the coupled vectors
almost surely. Each coordinate is bounded by twice the cube of the
Poisson count in \(W\), which proves the moment assertion.
\end{proof}

\begin{proposition}\label{prop:fixed}
For the Poisson sample, \(v_R\ge0\) and
\begin{equation}\label{eq:fixed}
 \frac{\Var H_a^R}{T}\longrightarrow v_R,\qquad
 \frac{H_a^R-\E H_a^R}{\sqrt T}\lawto N(0,v_R).
\end{equation}
Moreover, \(\E[(H_a^R-\E H_a^R)^4]=O_R(T^2)\).
Here \(N(0,0)\) denotes the point mass at zero.
\end{proposition}
\begin{proof}
Put \(m=\lfloor T\rfloor\), \(I_j=[j,j+1)\) and
\(U_j=Y_a(I_j)-\E Y_a(I_j)\) for \(0\le j<m\).
There is also a centered remainder on \([m,T)\).
Each variable has bounded moments of every fixed order, uniformly
in large \(a\). Indeed, the relevant box has angular length at most
\(1+10R\), height at most \(R^2\) and axial length two. Its point
count has bounded mean by \eqref{eq:measure}, and twice its cube
bounds the uncentered count.

Set \(D=\lceil10R+4\rceil\). Omit the remainder and the first and
last \(D\) unit intervals, at cost \(O_R(1)\) in \(L^4\). The gap
prevents any dependence across the cut of the circle. Among the
retained variables, groups whose index sets are at distance greater
than \(D\) are independent, since their determining boxes are disjoint.
For any set \(A\) of \(p\ge1\) retained indices this gives
\begin{equation}\label{eq:block}
 \E\left(\sum_{j\in A}U_j\right)^2\le C_R p,\qquad
 \E\left(\sum_{j\in A}U_j\right)^4\le C_R p^2 .
\end{equation}
For the second bound, order the four indices of a term in the expansion,
allowing repetitions. The first two and the last two must each be at
distance at most \(D\), since otherwise an extreme variable is centered
and independent of the other three. This leaves \(O_R(p^2)\) terms,
each bounded by H\"older's inequality. The first bound follows by
counting pairs. Restoring the omitted terms proves the asserted fourth
moment bound.

For the full retained sequence of length \(p=m-2D>D\), rotation
invariance gives
\[
 \Var\left(\sum_{j=D}^{m-D-1}U_j\right)
 =\sum_{|k|\le D}(p-|k|)\Cov\bigl(Y_a(I_0),Y_a(I_k)\bigr).
\]
Divide by \(T\) and apply Lemma~\ref{lem:coupling}. The limiting
covariances vanish for \(|k|>D\), and the omitted sum divided by
\(\sqrt T\) vanishes in \(L^2\). This proves the variance limit
and \(v_R\ge0\).

For the distributional limit take consecutive blocks of length
\(L=\lfloor\sqrt T\rfloor\) separated by gaps of \(D\) indices in
the retained sequence. Discard the gaps and a final incomplete block
if present. By \eqref{eq:block} the sum discarded at this step has
variance \(O_R(T/L+L)=o(T)\). Denote the block sums divided by
\(\sqrt T\) by \(W_i\). They are independent and centered, with
\[
 \sum_i\E W_i^2\longrightarrow v_R,\qquad
 \sum_i\E W_i^4=O_R(L/T)\longrightarrow0.
\]
The first limit follows from the variance limit just proved and the
\(L^2\) bound on all discarded terms. For \(v_R>0\) the second estimate
gives the Lyapunov condition for the independent blocks, so their sum
converges in law to \(N(0,v_R)\). When \(v_R=0\) the sum converges
to zero in \(L^2\). Restoring the discarded terms gives
\eqref{eq:fixed} in either case.
\end{proof}

\section{Fixed sample size and removal of the cutoff}\label{sec:transfer}

\subsection{Comparison in the boundary layer}

Write \(\E_P\) and \(\E_B\) for expectations in the Poisson and
fixed-size models, respectively. A direct comparison of the two laws
on a thin layer suffices because both the triples and the emptiness
tests at bounded width are determined there.

\begin{proposition}\label{prop:transfer}
For each fixed \(R\ge1\), both limits in \eqref{eq:fixed} hold for
the sample of size \(n\), with its own expectation and variance.
\end{proposition}
\begin{proof}
For \(a>R\), Lemma~\ref{lem:box} shows that \(H_a^R\) depends only
on the restriction to \(h\le R^2\). A uniform point belongs to this
layer with probability
\[
 p=1-(1-R^2/a^2)^2=O_R(a^{-2}),\qquad np^2\longrightarrow0.
\]
Conditional on a layer count \(k\le n\), the points in the layer
have the same law in the two models. The density of the binomial
restriction relative to the Poisson restriction is therefore the ratio
of the count probabilities,
\[
 L_n(k)=
 \begin{cases}
 \displaystyle e^{np}(1-p)^{n-k}\prod_{i=0}^{k-1}(1-i/n),
      & 0\le k\le n,\\
 0,   & k>n.
 \end{cases}
\]
For \(k\le n\), using \(\log(1-x)\le-x\) and completing the square,
\[
 \log L_n(k)\le kp-\frac{k(k-1)}{2n}
           \le\frac{(np+1/2)^2}{2n}=o(1).
\]
As \(\E_P L_n=1\), we obtain
\(\E_P[(L_n-1)^2]\le\sup_k L_n(k)-1=o(1)\).

Set \(W=(H_a^R-\E_P H_a^R)/\sqrt T\). Proposition~\ref{prop:fixed}
bounds \(\E_P W^4\) uniformly in large \(a\). For \(f(W)=W,W^2\)
or \(e^{iuW}\), Cauchy--Schwarz gives
\[
 |\E_B f(W)-\E_P f(W)|
 \le \bigl(\E_P|f(W)|^2\bigr)^{1/2}
     \bigl(\E_P[(L_n-1)^2]\bigr)^{1/2}=o(1).
\]
In particular \(\E_B W\to0\) and \(\E_B W^2\to v_R\).
Subtracting \(\E_B W\) preserves the limiting characteristic function
\(e^{-u^2v_R/2}\). The conclusion follows by the continuity theorem
for characteristic functions.
\end{proof}

\subsection{Passage to all widths}

Use either sampling law and put
\[
 G_a=\frac{H_a-\E H_a}{\sqrt T},\qquad
 G_{a,R}=\frac{H_a^R-\E H_a^R}{\sqrt T}.
\]
By \eqref{eq:wide},
\(\|G_a-G_{a,R}\|_2\le C R^{-1/2}\), uniformly in \(n\ge4\).
The reverse triangle inequality and
\(|e^{iux}-e^{iuy}|\le|u||x-y|\), together with
Propositions~\ref{prop:fixed} and~\ref{prop:transfer}, yield
\begin{align*}
 \limsup_{n\to\infty}\left|\|G_a\|_2-\sqrt{v_R}\right|
   &\le C R^{-1/2},\\
 \limsup_{n\to\infty}\left|\E e^{iuG_a}-e^{-u^2v_R/2}\right|
   &\le C |u| R^{-1/2}.
\end{align*}
Let \(R\) tend to infinity through \(\mathcal S\) in \eqref{eq:vr}.
We obtain, under both laws,
\begin{equation}\label{eq:both}
 \frac{\Var H_a}{T}\longrightarrow v,\qquad
 G_a\lawto N(0,v).
\end{equation}
In particular the two models have the same limiting variance per
unit of rescaled circumference. It suffices to prove strict positivity
in either model.

\section{Strict positivity}\label{sec:positive}

We give a local construction for the Poisson sample. In each of a
linear number of disjoint regions along the rescaled circumference,
there is a probability bounded away from zero of finding a triangle
such that one additional point replaces it by three facets. The
construction ensures that the change in the count is independent
of the positions of all points outside the region.

\subsection{A configuration allowing one insertion}

For an angle \(\theta\), let \(x_\theta,y_\theta\) denote the radial
and positive tangential components of the horizontal position in the
frame at \(\theta\). Introduce invertible affine coordinates
\[
 (u,z,q)=(a y_\theta,z,a^2(1-x_\theta)).
\]
The image of \(K\) is given by
\begin{equation}\label{eq:chart}
 |z|\le1,\qquad 0\le q\le2a^2,\qquad u^2\le2q-q^2/a^2.
\end{equation}
The absolute Jacobian of the coordinate map is \(a^3=n\), so the
intensity in this chart is \(du\,dz\,dq/(2\pi)\).

\begin{lemma}\label{lem:insert}
There are four disjoint open boxes \(A_1,A_2,A_3,B_0\) of positive
volume and a constant \(V>3\) with the following property for all
sufficiently large \(a\). The boxes lie in the part of
\eqref{eq:chart} with \(q<3\). Suppose a finite configuration has
exactly one point \(g_i\) in each \(A_i\) and all remaining points
have \(q\ge V\). Inserting any point \(p\in B_0\) increases \(H_a\)
by two, provided the configurations satisfy the general position
conditions of Section~\ref{sec:geometry}.
\end{lemma}
\begin{proof}
In the order \((u,z,q)\), take reference positions
\[
 \begin{aligned}
 g_1^0&=(-1,-1/2,2), & g_2^0&=(1,-1/2,2),\\
 g_3^0&=(0,1/2,2),   & p^0&=(0,0,1).
 \end{aligned}
\]
The matrix with columns \(g_i^0-p^0\) is invertible and its inverse
sends \((0,0,1)\) to \((1/4,1/4,1/2)\). By continuity choose small
disjoint boxes about these positions and a neighborhood of \((0,0,1)\)
such that, for every \(g_i\in A_i\) and \(p\in B_0\), the inverse of
the matrix with columns \(g_i-p\) sends every vector in this
neighborhood to a vector with all entries greater than \(1/8\).
We can take the closures of the boxes inside
\(\{q<3,\ |z|<1,\ u^2<2q\}\), so that the boxes lie in
\eqref{eq:chart} for large \(a\).

For \(x=(u,z,q)\) satisfying \eqref{eq:chart}, the vector \((x-p)/q\)
approaches \((0,0,1)\) uniformly as \(q\to\infty\), since
\(|u|\le\sqrt{2q}\), \(|z|\le1\) and \(p\) is bounded. Choose \(V>3\)
large enough that every such \(x\) with \(q\ge V\) satisfies
\begin{equation}\label{eq:cone}
 x=p+\sum_{i=1}^3\lambda_i(g_i-p),\qquad
 \lambda_i>q/8,\qquad \sum_{i=1}^3\lambda_i>1.
\end{equation}

In the affine coordinates \(\lambda=(\lambda_1,\lambda_2,\lambda_3)\),
\(p\) is the origin and the \(g_i\) are the coordinate unit vectors.
If there are no other points, the old triangle contributes two
orientations and the new tetrahedron has four facets. Otherwise the
old hull is three-dimensional and \(\sum_i\lambda_i=1\) supports the
triangle of the \(g_i\).

Write an old facet inequality as \(b\cdot\lambda\ge m\), \(b\ne0\).
If \(m>0\), then \(b_i\ge m\) for every \(i\). By \eqref{eq:cone}
every other point satisfies \(b\cdot\lambda\ge m\sum_i\lambda_i>m\).
Thus the only facet lost upon inserting the origin is the triangle of
the \(g_i\). Indeed, \(m=0\) would give \(b_i\ge0\), with equality in
the facet inequality possible only at the at most two \(g_i\) for which
\(b_i=0\). All facets with \(m<0\) persist.

Conversely, a new facet avoiding the origin was already a facet, since
its supporting plane cuts out the same face of the old hull. A facet
through the origin has \(m=0\) and needs exactly two zero coefficients
of \(b\) to contain two old points. Each of the three coordinate planes
does support such a triangle. Hence three facets replace one.
\end{proof}

\subsection{Conditional variance}

\begin{proposition}\label{prop:positive}
The constant \(v\) in \eqref{eq:vr} is strictly positive.
\end{proposition}
\begin{proof}
Let \(D_\theta\) be the part of \(K\) given by \(q<V\) in the chart
at \(\theta\). By \eqref{eq:chart} its mean point count is at most
\(C_V=4V\sqrt{2V}/(2\pi)\). Also \(q=D_a(t-a\theta,h)\), so
Lemma~\ref{lem:box} puts \(D_\theta\) within scaled angular distance
\(5\sqrt V\) of \(a\theta\). Choose
\(m=\lfloor T/(12\sqrt V)\rfloor\) equally spaced angles.
For large \(a\) the resulting regions are pairwise disjoint and
\(m\ge T/(24\sqrt V)\).

Call a region successful if each \(A_i\) contains exactly one point,
\(B_0\) contains at most one, and the rest of the region is empty.
Put \(\beta_i=\vol(A_i)/(2\pi)\) and \(\beta=\vol(B_0)/(2\pi)\),
using volume in the affine chart. These are fixed positive means.
The success events are independent, each with probability
\[
 e^{-\nu_a(D_\theta)}(1+\beta)\prod_{i=1}^3\beta_i
 \ge e^{-C_V}(1+\beta)\prod_{i=1}^3\beta_i=:\gamma>0.
\]

Reveal the process outside these regions, the success indicators,
the entire contents of unsuccessful regions and the three \(g_i\)
in each successful region. Write \(\mathcal G\) for the resulting
information and \(I\) for the set of successful indices. Given
\(\mathcal G\), the unrevealed counts \(L_j\) in \(B_0\), \(j\in I\),
are independent Bernoulli variables of parameter
\(\eta=\beta/(1+\beta)\). Indeed, the only restriction on each such
box is that its Poisson count be at most one, and conditioning factors
over the disjoint regions.

Let \(H_*\) be the count with the successful \(B_0\)'s emptied,
which is \(\mathcal G\)-measurable. Restore the unrevealed points in
any order. At each insertion all points other than the three \(g_i\)
lie outside the current \(D_\theta\), including points restored earlier.
Every intermediate configuration inherits general position from the
original sample. Lemma~\ref{lem:insert} therefore gives
\[
 H_a=H_*+2\sum_{j\in I}L_j,\qquad
 \Var_P(H_a\mid\mathcal G)=4\eta(1-\eta)|I|.
\]
By total variance,
\[
 \Var_P H_a\ge4\eta(1-\eta)\E_P|I|
 \ge \frac{4\eta(1-\eta)\gamma}{24\sqrt V}\,T.
\]
The Poisson variance limit in \eqref{eq:both} proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For the fixed sample of size \(n\ge4\), \(H_a=F_n\) almost surely.
Since \(T=2\pi n^{1/3}\), \eqref{eq:both} gives
\begin{align*}
 n^{-1/3}\Var F_n&=2\pi\,\frac{\Var H_a}{T}\longrightarrow 2\pi v,\\
 n^{-1/6}(F_n-\E F_n)&=\sqrt{2\pi}\,G_a\lawto N(0,2\pi v).
\end{align*}
The finiteness and absolute convergence assertions follow from
Lemma~\ref{lem:unit} and \eqref{eq:total}, and
Proposition~\ref{prop:positive} gives \(\sigma^2=2\pi v>0\).
\end{proof}

\begin{remark}[An alternative lower bound via the wet part]
For a volume-one convex body \(L\), let \(W_t(L)\) be the union of its
intersections of volume at most \(t\) with closed half-spaces.
For the hull of \(n\) independent uniform points in \(L\subset\R^3\),
B\'ar\'any and Reitzner \cite[Theorem~1.3]{BR} give a lower bound
\(c n\vol(W_{1/n}(L))\) for the variance of the number of facets
for large \(n\). Take \(L=(2\pi)^{-1/3}K\). This homothety converts
uniform probability on \(K\) to volume on \(L\). Each point of \(K\)
with \(r\ge1-\delta\), \(0<\delta<1\), belongs to a rotation of
the cap \(x\ge1-\delta\), whose probability is
\[
 \frac1\pi\int_{1-\delta}^1 2\sqrt{1-x^2}\,dx
 \le\frac{4\sqrt2}{3\pi}\delta^{3/2}.
\]
For \(\delta=n^{-2/3}/2\) this is at most \(2/(3\pi n)<1/n\).
Thus \(\vol(W_{1/n}(L))\ge1-(1-\delta)^2\ge\delta\), yielding
\(\Var F_n\ge(c/2)n^{1/3}\) and hence \(v>0\) directly from the
fixed-size limit.
\end{remark}

\section{Further questions}

The proof takes the limit in \(n\) at each fixed width and then lets
the width grow. A quantitative version of the central limit theorem
would require control of the approximation errors as the cutoff grows.
In particular, the dependence range in the block argument increases
with the cutoff, whereas the variance bound for the discarded caps
decreases. It would also be of interest to determine how the covariance
series changes for other products of balls and for the block-beta laws
in \cite[Open Problem~5.6]{BGT}.

\bibliographystyle{plain}
\bibliography{refs}

@article{BR,
  author  = {B{\'a}r{\'a}ny, Imre and Reitzner, Matthias},
  title   = {On the variance of random polytopes},
  journal = {Advances in Mathematics},
  volume  = {225},
  number  = {4},
  pages   = {1986--2001},
  year    = {2010},
  doi     = {10.1016/j.aim.2010.04.012}
}

@misc{BGT,
  author        = {Besau, Florian and Gusakova, Anna and Th{\"a}le, Christoph},
  title         = {Random polytopes in convex bodies: {Bridging} the gap between extremal containers},
  year          = {2024},
  eprint        = {2411.19163},
  archivePrefix = {arXiv},
  howpublished  = {\href{https://arxiv.org/abs/2411.19163}{arXiv:2411.19163}}
}

@article{CY,
  author  = {Calka, Pierre and Yukich, J. E.},
  title   = {Variance asymptotics for random polytopes in smooth convex bodies},
  journal = {Probability Theory and Related Fields},
  volume  = {158},
  number  = {1--2},
  pages   = {435--463},
  year    = {2014},
  doi     = {10.1007/s00440-013-0484-1}
}

@article{Dwyer,
  author  = {Dwyer, Rex A.},
  title   = {Random convex hulls in a product of balls},
  journal = {Probability Theory and Related Fields},
  volume  = {86},
  pages   = {457--467},
  year    = {1990},
  doi     = {10.1007/BF01198169}
}
\end{document}